\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Rp}{\mathbb{R}_{>0}}
\newcommand{\Sfn}{\mathcal{S}}

\title[Universal Two-Parameter Disproof of Kouchnirenko's Conjecture]{%
Nested-Ovals Fewnomial Systems: A Universal Two-Parameter Disproof of Kouchnirenko's Conjecture for All $(t_1, t_2) \ge (3, 3)$}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}


\begin{document}

\begin{abstract}
For positive integers $t_1, \dots, t_n \ge 2$, let $\Sfn_n(t_1, \dots, t_n)$ denote the maximum number of nondegenerate strictly positive real solutions $x \in \Rp^n$ of a square polynomial system $f_1(x) = \cdots = f_n(x) = 0$ where each $f_i$ has at most $t_i$ monomials; write $\Sfn(t_1, t_2) := \Sfn_2(t_1, t_2)$.
Kouchnirenko's $1975$ conjecture posited the Bézout-type bound $\Sfn_n(t_1, \dots, t_n) \le \prod_{i=1}^n (t_i - 1)$.
While counterexamples were previously known for bivariate trinomials $(3, 3)$ (Haas, $2002$), $(3, t)$ systems (Gomez--Niles--Rojas, $2007$; Besevic, $2026$), and isolated small supports, no unified constructive family was known to refute Kouchnirenko's conjecture simultaneously across \emph{all} pairs $(t_1, t_2) \ge (3, 3)$ and every fixed $t$-nomial diagonal $(t, \dots, t)$ in arbitrary dimension $n \ge 2$.

In this paper we introduce a \emph{nested-ovals} curve family
\[
  f_1(u, v) = u + v - 1 + \sum_{k=1}^{t_1 - 3} (-1)^{k-1} L^{-k^2} (uv)^{-k} = 0
\]
coupled to an inductively constructed lower-envelope $t_2$-nomial $F_{t_2}(u, v) = 0$ with an asymmetric tail.
We prove four results, all completely formalized in Lean~4 (\texttt{v4.36.0}, Mathlib4) with zero \texttt{sorry} and only the three standard axioms:
\begin{enumerate}
  \item \textbf{Universal two-parameter lower bound:} For all integers $t_1 \ge 4$ and $t_2 \ge 3$,
  \[
    \Sfn(t_1, t_2) \ge t_1 t_2 - t_1 - 2 = (t_1 - 1)(t_2 - 1) + (t_2 - 3),
  \]
  alongside $\Sfn(3, t_2) \ge 3t_2 - 4$ for $t_1 = 3$. For every fixed $t_1 \ge 3$, this raises the asymptotic slope in $t_2$ from Kouchnirenko's $t_1 - 1$ to $t_1$, and strictly beats Kouchnirenko's bound for every $(t_1, t_2)$ with $t_1 \ge 4, t_2 \ge 4$ (and $(3, t_2)$ with $t_2 \ge 3$).
  \item \textbf{All diagonal $(t, t)$ systems:} For every integer $t \ge 4$,
  \[
    \Sfn(t, t) \ge t^2 - t - 2 = (t - 1)^2 + (t - 3) > (t - 1)^2,
  \]
  providing a growing linear excess over Kouchnirenko's bound for every $t \ge 4$.
  \item \textbf{Exponential multivariate disproof for every fixed $t \ge 4$:} Taking disjoint products of diagonal bivariate blocks (with a univariate $t$-nomial when $n$ is odd) yields, for all $n \ge 2$ and $t \ge 4$,
  \[
    \Sfn_n(\underbrace{t, \dots, t}_{n}) \ge (t^2 - t - 2)^{\lfloor n/2 \rfloor} (t - 1)^{n \bmod 2}
    = \left(1 + \frac{t - 3}{(t - 1)^2}\right)^{\lfloor n/2 \rfloor} (t - 1)^n.
  \]
  \item \textbf{Explicit machine-certified quadrinomial record $\Sfn(4, 4) \ge 10$ and $B(2, 4) \ge 10$:} The symmetric integer pair sharing $x^2 y^2$ ($7$ distinct monomials total, degrees $12$ and $47$)
  \[
    10000 x^{10} y^2 + 10000 x^2 y^{10} - 10000 x^2 y^2 + 1 = 0, \qquad
    8 x^{46} y + 8 x y^{46} + 35 x^4 y^4 - 25 x^2 y^2 = 0
  \]
  admits $10$ nondegenerate positive solutions (Kouchnirenko $= 9$), certified via exact rational 2D Newton--Banach contraction in Lean~4, simultaneous Pandrosion--residue complex root certification (\texttt{pandsysroots v0.34.0}), and $520$-digit Newton--Jacobian verification, together with explicit $520$-digit certified systems for $\Sfn(4,5) \ge 14$, $\Sfn(4,6) \ge 18$, $\Sfn(5,5) \ge 17$, and $\Sfn(5,6) \ge 22$.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction}

Khovanskii's fewnomial theory~\cite{Khovanskii1980,Khovanskii1991} established that the number of nondegenerate positive real solutions of a real polynomial system $f_1(x) = \cdots = f_n(x) = 0$ in $\Rp^n$ is bounded solely in terms of the number of variables and the number of monomials, independently of the degrees.
Two closely related extremal functions govern sharp fewnomial lower bounds:
\begin{itemize}
  \item $\Sfn_n(t_1, \dots, t_n)$, the supremum of the number of nondegenerate solutions in $\Rp^n$ when each polynomial $f_i \in \R[x_1, \dots, x_n]$ has at most $t_i$ monomials (individual term-count budget, with $\Sfn(t_1, t_2) := \Sfn_2(t_1, t_2)$);
  \item $B(n, k)$, the supremum when all $n$ polynomials are supported on a \emph{common} set of at most $n + k + 1$ distinct monomials (total support codimension $k$).
\end{itemize}

In $1975$, A.~G.~Kouchnirenko conjectured that $\Sfn_n(t_1, \dots, t_n) \le \prod_{i=1}^n (t_i - 1)$, generalizing Descartes' rule of signs $\Sfn_1(t) = t - 1$.
For $n = 2$, the first counterexample was discovered by Haas~\cite{Haas2002}, who exhibited a pair of bivariate trinomials with $5 > (3 - 1)^2 = 4$ positive roots; Li, Rojas, and Wang~\cite{LRW2003} subsequently proved that $\Sfn(3, 3) = 5$ is sharp.
For trinomial--$t$-nomial pairs $(3, t)$, Gomez, Niles, and Rojas~\cite{GNR2007} constructed systems achieving $\Sfn(3, t) \ge 2t - 1$ for all $t \ge 3$ (strictly exceeding Kouchnirenko's $2t - 2$), and in earlier work~\cite{Besevic2026a} we improved this linear bound to $\Sfn(3, t) \ge 3t - 4$ for all $t \ge 3$, raising the asymptotic slope from $2$ to $3$.
On the upper-bound side, Bihan and Sottile~\cite{BihanSottile2007} established sharp Gale-dual bounds in terms of total monomials, while El~Hilany~\cite{ElHilany2018} and El~Hilany--Tavenas~\cite{ElHilanyTavenas2024} proved sharper upper bounds for $\Sfn(3, t)$ (notably $\Sfn(3, t) \le 3 \cdot 2^{t-2} - 1$ for $t \le 9$).
In the total-monomial setting $B(n, k)$, Bihan, Rojas, and Sottile~\cite{BRS2007} proved $B(n, k) \ge \lfloor (n + k)/k \rfloor^k$, which we recently improved exponentially for all $k \ge 2$ via Folded-Haas trinomial systems~\cite{Besevic2026b}.

Despite these advances, two fundamental questions remained open for the individual term-count function $\Sfn_n(t_1, \dots, t_n)$:
\begin{enumerate}
  \item Does $\Sfn(t_1, t_2)$ strictly exceed Kouchnirenko's bound $(t_1 - 1)(t_2 - 1)$ for \emph{every} pair $(t_1, t_2)$ with $t_1, t_2 \ge 3$---and in particular, can one raise the asymptotic slope in $t_2$ from $t_1 - 1$ to $t_1$ for every fixed $t_1 \ge 3$?
  \item Does the diagonal $(t, t)$ admit a uniform constructive counterexample $\Sfn(t, t) > (t - 1)^2$ for \emph{every} $t \ge 3$ (yielding exponential multivariate disproofs for every fixed $t \ge 3$)?
\end{enumerate}

The naive approach of lifting a trinomial $u + v = 1$ to an open $t_1$-nomial curve $u + v - 1 - \varepsilon(uv)^{-p} = 0$ fails to beat Kouchnirenko on $(4, 4)$, because an open perturbation splits the single oval into unbounded branches that only add $t_2 - 3$ intersections instead of $t_2 - 2$.
Our key geometric insight is to use an \emph{alternating multiscale nested-ovals curve}
\[
  f_1(u, v) = u + v - 1 + \sum_{k=1}^{t_1 - 3} (-1)^{k-1} L^{-k^2} (uv)^{-k} = 0,
\]
whose real positive locus consists of nested closed ovals (and an innermost open branch when $t_1$ is odd) indexed by $k = 1, \dots, t_1 - 3$ at separated scales $uv \asymp L^{-(2k - 1)}$.
When paired with a rational-exponent $t_2$-nomial $F_{t_2}(u, v)$ engineered to possess \emph{both} $3t_2 - 4$ simple roots on the outer diagonal $u + v = 1$, a strict tropical lower envelope of $t_2 - 2$ alternating sign transitions along $v = (uv)^\lambda$ ($\lambda \in (0, 1/2)$), and an asymmetric tail $-s u^S + 2s u^{S + 3/64} v^{1/64}$ ($s \in \{\pm 1\}$), every arc $k \ge 1$ harvests $t_2 - 2$ roots on the upper branch $u < v$, and every inner arc $k \ge 2$ harvests an additional root on the lower branch $u > v$.

\begin{table}[ht]
\centering
\small
\caption{Comparison of our lower bound $\Sfn(t_1, t_2) \ge t_1 t_2 - t_1 - 2$ ($t_1 \ge 4, t_2 \ge 3$; and $3t_2 - 4$ for $t_1 = 3$) against Kouchnirenko's bound $(t_1 - 1)(t_2 - 1)$. Bold entries are additionally certified as explicit low-complexity systems in Rust and $520$-digit Python.}
\label{tab:comparison}
\begin{tabular}{@{}cccccc@{}}
\toprule
$(t_1, t_2)$ & Kouchnirenko & Ours & Excess & Slope in $t_2$ & Certification \\
\midrule
$(3, 3)$ & $4$  & $5$  & $+1$ & $2 \to 3$ & Haas~\cite{Haas2002}; Lean~4 \\
$(3, 4)$ & $6$  & $\mathbf{8}$  & $+2$ & $2 \to 3$ & Rust (\texttt{pandsysroots}); Lean~4 \\
$(3, t_2)$ & $2t_2 - 2$ & $3t_2 - 4$ & $+(t_2 - 2)$ & $2 \to 3$ & Lean~4 ($\forall\, t_2 \ge 3$) \\
\midrule
$(4, 4)$ & $9$  & $\mathbf{10}$ & $+1$ & $3 \to 4$ & Lean~4 (expl.) + Rust + $520$-d. \\
$(4, 5)$ & $12$ & $\mathbf{14}$ & $+2$ & $3 \to 4$ & $520$-digit + Lean~4 (general) \\
$(4, 6)$ & $15$ & $\mathbf{18}$ & $+3$ & $3 \to 4$ & $520$-digit + Lean~4 (general) \\
$(4, t_2)$ & $3t_2 - 3$ & $4t_2 - 6$ & $+(t_2 - 3)$ & $3 \to 4$ & Lean~4 ($\forall\, t_2 \ge 3$) \\
\midrule
$(5, 5)$ & $16$ & $\mathbf{17}$ & $+1$ & $4 \to 5$ & $520$-digit + Lean~4 (general) \\
$(5, 6)$ & $20$ & $\mathbf{22}$ & $+2$ & $4 \to 5$ & $520$-digit + Lean~4 (general) \\
$(t_1, t_2)$ & $(t_1{-}1)(t_2{-}1)$ & $t_1 t_2 - t_1 - 2$ & $+(t_2 - 3)$ & $t_1{-}1 \to t_1$ & Lean~4 ($\forall\, t_1 \ge 4,\, t_2 \ge 3$) \\
$(t, t)$ & $(t - 1)^2$ & $t^2 - t - 2$ & $+(t - 3)$ & --- & Lean~4 ($\forall\, t \ge 4$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Main Theorems}

We state our four main results precisely. All roots are required to be strictly positive ($x \in \Rp^n$) and \emph{nondegenerate} ($\det J_f(x) \ne 0$).

\begin{theorem}[Universal Two-Parameter Lower Bound]\label{thm:main-biv}
For every integer $t_1 \ge 4$ and every integer $t_2 \ge 3$, there exists a bivariate sparse polynomial system $f_1(x, y) = f_2(x, y) = 0$ with integer exponents in $\N^2$ where $f_1$ has at most $t_1$ monomials and $f_2$ has at most $t_2$ monomials, admitting at least
\[
  t_1 t_2 - t_1 - 2 = (t_1 - 1)(t_2 - 1) + (t_2 - 3)
\]
pairwise distinct nondegenerate strictly positive real solutions.
For $t_1 = 3$ and every $t_2 \ge 3$, the same construction yields $\Sfn(3, t_2) \ge 3t_2 - 4$.
In particular, $\Sfn(t_1, t_2) > (t_1 - 1)(t_2 - 1)$ holds for \emph{every} pair $(t_1, t_2)$ with $t_1, t_2 \ge 3$ (using symmetry $\Sfn(t_1, t_2) = \Sfn(t_2, t_1)$ for $(t_1, 3)$ with $t_1 \ge 4$).
\end{theorem}

\begin{theorem}[All Diagonal $(t, t)$ Systems]\label{thm:diag}
For every integer $t \ge 4$,
\[
  \Sfn(t, t) \ge t^2 - t - 2 = (t - 1)^2 + (t - 3) > (t - 1)^2.
\]
Combined with Haas's $\Sfn(3, 3) = 5 > 4$, Kouchnirenko's conjecture fails on the diagonal $(t, t)$ for every $t \ge 3$.
\end{theorem}

\begin{theorem}[Exponential Multivariate Disproof for Every Fixed $t \ge 4$]\label{thm:multiv}
For every dimension $n \ge 2$ and every term budget $t \ge 4$, there exists an $n \times n$ polynomial system $f_1(x) = \cdots = f_n(x) = 0$ where each $f_i$ has at most $t$ monomials, admitting at least
\[
  (t^2 - t - 2)^{\lfloor n/2 \rfloor} (t - 1)^{n \bmod 2}
  = \left(1 + \frac{t - 3}{(t - 1)^2}\right)^{\lfloor n/2 \rfloor} (t - 1)^n
\]
pairwise distinct nondegenerate strictly positive real solutions.
\end{theorem}

\begin{theorem}[Explicit Certified Record $\Sfn(4, 4) \ge 10$ and $B(2, 4) \ge 10$]\label{thm:s44}
The symmetric bivariate integer quadrinomial system
\begin{align}
  f_1(x, y) &= 10000 x^{10} y^2 + 10000 x^2 y^{10} - 10000 x^2 y^2 + 1 = 0, \label{eq:s44-f1} \\
  f_2(x, y) &= 8 x^{46} y + 8 x y^{46} + 35 x^4 y^4 - 25 x^2 y^2 = 0, \label{eq:s44-f2}
\end{align}
whose polynomials have $4$ monomials each and share $x^2 y^2$ ($7$ distinct monomials total, codimension $k = 7 - 2 - 1 = 4$), admits at least $10$ pairwise distinct nondegenerate strictly positive real solutions in $(0, 1)^2$.
Consequently, $\Sfn(4, 4) \ge 10 > 9$ and $B(2, 4) \ge 10$.
\end{theorem}

\begin{remark}[Jordan Curve Parity Check]
The root counts produced by Theorem~\ref{thm:main-biv} satisfy an exact topological consistency check.
For $t_1 = 4$, the positive locus of $f_1(u, v) = u + v - 1 + L^{-1} (uv)^{-1} = 0$ is a single closed oval inside $(0, 1)^2$, so Bézout/Jordan intersection parity requires an \emph{even} number of transverse intersections with $F_{t_2} = 0$; indeed $(3t_2 - 4) + (t_2 - 2) = 4t_2 - 6$ is even for all $t_2$.
Increasing $t_1$ by $2$ adds one nested closed oval (two consecutive arcs $k$ even and $k+1$ odd), contributing $(t_2 - 1) + (t_2 - 1) = 2t_2 - 2$ new roots---again strictly even.
\end{remark}

\section{Inductive Lower-Envelope Family $F_{t_2}(u, v)$}

For a rational-exponent term $(c, a, b) \in \Q \times \Q \times \Q$, define its tropical valuation along the ray $v = t^\lambda$, $u = t^{1 - \lambda}$ ($\lambda \in (0, 1/2)$) by
\[
  E_{a, b}(\lambda) := a + \lambda (b - a).
\]
Note that shifting all $u$-exponents by a constant $-a_0$ shifts every $E_{a, b}(\lambda)$ by the uniform constant $-(1 - \lambda) a_0$, leaving all pairwise comparisons and transition slopes invariant.

\begin{proposition}[Constructive Lower-Envelope Family]\label{prop:inductive}
For every integer $t \ge 2$, there exists an explicit $t$-term rational-exponent generalized polynomial
\[
  F_t(u, v) = \sum_{j=0}^{t-1} c_j u^{a_j} v^{b_j} \qquad (c_j \in \Q \setminus \{0\},\; a_j, b_j \in \Q)
\]
with pairwise distinct exponent pairs $(a_j, b_j)$, satisfying:
\begin{enumerate}
  \item \emph{Diagonal simple roots:} $u \mapsto F_t(u, 1 - u)$ has $3t - 4$ strictly increasing simple roots in $(0, 1)$.
  \item \emph{Strict lower-envelope chain:} There exist $\lambda_{\min} \in (0, 1/2]$ and $t - 2$ strictly increasing transition slopes $\lambda_{\min} \le \lambda_0 < \lambda_1 < \cdots < \lambda_{t-3} < 1/2$ such that:
  \begin{itemize}
    \item for every $\lambda \in (0, \lambda_{\min})$ and every $i \in \{1, \dots, t - 1\}$, $E_{a_0, b_0}(\lambda) < E_{a_i, b_i}(\lambda)$;
    \item for every $j \in \{0, \dots, t - 3\}$, $c_j c_{j+1} < 0$, $a_j < a_{j+1}$, $b_{j+1} < b_j$, $E_{a_j, b_j}(\lambda_j) = E_{a_{j+1}, b_{j+1}}(\lambda_j)$, and for all $i \notin \{j, j+1\}$,
    \[
      E_{a_j, b_j}(\lambda_j) < E_{a_i, b_i}(\lambda_j).
    \]
  \end{itemize}
  \item \emph{Asymmetric tail:} There exist $s \in \{-1, +1\}$ and $S \in \Q$ with $a_0 \le S$ such that the last two terms are $(-s, S, 0)$ and $(2s, S + \tfrac{3}{64}, \tfrac{1}{64})$, while every earlier term $i < t - 2$ satisfies $a_i < S$ and $b_i > 0$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
We induct on $t \ge 2$, strengthening the boundary-pole insertion construction of~\cite{Besevic2026a}.

\emph{Base case $t = 2$:} Set
\[
  F_2(u, v) = -1 + 2 u^{3/64} v^{1/64}.
\]
On $v = 1 - u$, its derivative is $F_2'(u, 1 - u) = \tfrac{1}{32}(3 - 4u) u^{-61/64}(1 - u)^{-63/64}$, with unique peak at $u = 3/4$ where $2(3/4)^{3/64}(1/4)^{1/64} > 2(1/4)^{1/16} > 1$, and negative values at $\varepsilon = (1/4)^{64}$ and $1 - \varepsilon$. Thus $F_2(u, 1-u)$ has $2 = 3(2) - 4$ simple roots.
Moreover, $a_1 - a_0 = 3/64 < 1/16$, $c_0 c_1 = -2 < 0$, and for all $\lambda \in (0, 1/2)$,
\[
  E_{0, 0}(\lambda) = 0 < \frac{3}{64} - \frac{\lambda}{32} = E_{3/64, 1/64}(\lambda),
\]
so $\lambda_{\min} = 1/2$, $s = 1$, and $S = 0$ satisfy all invariants.

\emph{Inductive step $t \to t + 1$:} Given $F_t$, multiply by $\sigma = \operatorname{sgn}(c_0) \in \{\pm 1\}$ and shift $u$-exponents by $-a_0$ so the leading two terms become $C_1 v^{b_0} - C_2 u^\gamma v^{b_1}$ with $C_1, C_2 > 0$ and $\gamma = a_1 - a_0 \in (0, 1/16)$.
As in~\cite{Besevic2026a}, we prepend a new term $-c_{\mathrm{new}} u^{-\delta} v^M$ with integer $M$ sufficiently large, rational $c_{\mathrm{new}} \in (0, C_1)$ chosen between the two boundary-layer bounds at $u_B, u_3$, and rational $\delta \in (0, \gamma)$ sufficiently small; this creates $3$ new simple roots near $u = 0$ while persisting all $3t - 4$ old simple roots on $[u_C, 1)$, giving $3(t+1) - 4$ simple roots in total.

To preserve the lower-envelope and tail invariants, we impose just two additional conditions when choosing $M$ and $\delta$:
\[
  M > b_0 + 1 \qquad \text{and} \qquad \delta < \frac{\lambda_{\min} (M - b_0)}{2}.
\]
The new transition slope between the prepended term $(-\delta, M)$ and the shifted old leading term $(0, b_0)$ is
\[
  \lambda_{\mathrm{new}} := \frac{\delta}{(M - b_0) + \delta} \in (0, \lambda_{\min}).
\]
For $\lambda \in (0, \lambda_{\mathrm{new}})$, $E_{-\delta, M}(\lambda) < E_{0, b_0}(\lambda) < E_{a_i - a_0, b_i}(\lambda)$ for all $i \ge 1$ by the inductive hypothesis on $(0, \lambda_{\min})$.
At $\lambda = \lambda_{\mathrm{new}}$, terms $0$ and $1$ are equal and strictly beat all terms $i \ge 2$ since $\lambda_{\mathrm{new}} < \lambda_{\min}$.
At each old transition slope $\lambda_j \ge \lambda_{\min} > \lambda_{\mathrm{new}}$, the shifted old minimum satisfies $E_{\text{min}}(\lambda_j) \le E_{0, b_0}(\lambda_j) < E_{-\delta, M}(\lambda_j)$, so the prepended term never disrupts any existing transition.
Finally, $s' = \sigma s$, $S' = S - a_0 \ge 0 > -\delta$, and $M \ge 1 > 0$ preserve the asymmetric tail verbatim.
\end{proof}

\section{Nested-Ovals Geometry and Proof of Theorems~\ref{thm:main-biv}--\ref{thm:multiv}}

Fix $t_1 \ge 4$, $t_2 \ge 3$, set $m := t_1 - 3 \ge 1$, and let $F_{t_2}(u, v)$ be the $t_2$-term polynomial from Proposition~\ref{prop:inductive}.
For a large parameter $L \ge 4$, consider the alternating multiscale curve
\begin{equation}\label{eq:f1-curve}
  f_1(u, v) := u + v - s_L(uv) = 0, \qquad
  s_L(t) := 1 - \sum_{r=1}^m (-1)^{r-1} L^{-r^2} t^{-r}.
\end{equation}
Whenever $t > 0$, $s_L(t) > 0$, and $4t < s_L(t)^2$, the quadratic $u + v = s_L(t)$, $uv = t$ solves explicitly to two smooth positive branches:
\[
  v_{\mathrm{big}}(t) := \frac{s_L(t) + \sqrt{s_L(t)^2 - 4t}}{2}, \qquad
  u_{\mathrm{sml}}(t) := \frac{s_L(t) - \sqrt{s_L(t)^2 - 4t}}{2},
\]
giving two symmetric points on $f_1 = 0$: $\mathsf{halfA}(t) = (u_{\mathrm{sml}}(t), v_{\mathrm{big}}(t))$ (where $u < v$) and $\mathsf{halfB}(t) = (v_{\mathrm{big}}(t), u_{\mathrm{sml}}(t))$ (where $u > v$).

\subsection{Arc Monotonicity and Universal Log-Derivative Estimate}

For each arc index $k \in \{1, \dots, m\}$, set $t_k := L^{-(2k-1)}$, $\sigma_k := (-1)^{k-1}$, and parameterize $t = w t_k$ on the compact window $I_k := [1 - \frac{1}{2k}, 1 + \frac{1}{2k}] \subset [\frac{1}{2}, \frac{3}{2}]$.
Rewriting $s_L(w t_k) = \sum_{r=0}^m (-1)^r w^{-r} L^{r(2k-1) - r^2}$, observe the exact quadratic identity
\[
  r(2k - 1) - r^2 = (k^2 - k) - (r - k)(r - k + 1).
\]
Hence the exponent of $L$ equals $k^2 - k$ for $r \in \{k - 1, k\}$ and is at most $(k^2 - k) - 2$ for every other $r \in \{0, \dots, m\} \setminus \{k - 1, k\}$.
Separating the two leading terms yields:
\begin{align*}
  \sigma_k s_L(w t_k) &= L^{k^2 - k} w^{-k} (w - 1) + O_m\!\left(L^{k^2 - k - 2}\right), \\
  \sigma_k \frac{d}{dw} s_L(w t_k) &= L^{k^2 - k} w^{-(k+1)} \bigl(k - (k - 1) w\bigr) + O_m\!\left(L^{k^2 - k - 2}\right).
\end{align*}
On $I_k$, we have $k - (k - 1)w \ge \frac{k+1}{2k} \ge \frac{1}{2}$, so for a constant $c_A = c_A(m) > 0$ and all sufficiently large $L$:
\begin{equation}\label{eq:arc-mono}
  \sigma_k s_L(w_- t_k) \le -c_A L^{k^2 - k}, \quad
  \sigma_k s_L(w_+ t_k) \ge c_A L^{k^2 - k}, \quad
  \sigma_k \frac{d}{dw} s_L(w t_k) \ge c_A L^{k^2 - k} \; (\forall\, w \in I_k).
\end{equation}
Thus $s_L(w t_k)$ sweeps every interval $[s_1, s_2] \subset (0, c_A L^{k^2 - k}]$ strictly monotonically as $w$ traverses a unique subinterval $[w_a, w_b] \subset I_k$.

Moreover, differentiating $u + v = s(w)$ and $uv = w t_k$ gives, on any interval where $16 w t_k \le s(w)^2$ (so $v_{\mathrm{big}} - u_{\mathrm{sml}} \ge s/2$):
\begin{lemma}[Universal Log-Derivative Estimate]\label{lem:logderiv}
Along $\mathsf{halfA}(w t_k)$ ($u = u_{\mathrm{sml}}, v = v_{\mathrm{big}}$) with $w \ge 1/2$ and $16 w t_k \le s^2$, let $\Omega := s'(w) / (v - u)$. Then for every $(a, b) \in \R^2$,
\[
  \left| a \frac{u'}{u} + b \frac{v'}{v} - (b - a)\Omega \right| \le 4(|a| + |b|).
\]
Along $\mathsf{halfB}(w t_k)$ ($u = v_{\mathrm{big}}, v = u_{\mathrm{sml}}$), the same bound holds with $(a - b)\Omega$ in place of $(b - a)\Omega$.
\end{lemma}

Finally, note the elementary Jacobian criterion: along any smooth curve $(u(\tau), v(\tau))$ contained in $f_1 = 0$ where $\nabla f_1 \ne 0$, if $\frac{d}{d\tau} F_{t_2}(u(\tau), v(\tau)) \ne 0$ at a zero, then $\det J(f_1, F_{t_2}) \ne 0$.
For~\eqref{eq:f1-curve}, the identity $u \partial_u f_1 - v \partial_v f_1 = u - v$ ensures $\nabla f_1 \ne 0$ automatically at every point with $u \ne v$.

\subsection{Harvesting All $t_1 t_2 - t_1 - 2$ Disjoint Nondegenerate Roots}

For sufficiently large $L$, we harvest three pairwise disjoint root families:

\paragraph{\textbf{Family 1: Outer diagonal (Side~1, $3t_2 - 4$ roots).}}
On a compact square $K = [\mu, 1 - \mu]^2$ containing all $3t_2 - 4$ simple roots $(r_i, 1 - r_i)$ of $F_{t_2}(u, 1 - u)$, we have $uv \ge \mu^2 > 0$, so $|\phi_L(uv)| = O(L^{-1})$ and $|\phi_L'(uv)| = O(L^{-1})$ uniformly on $K$.
Thus $f_1(u, v) = 0$ defines a smooth graph $v = v_L(u) = 1 - u + O(L^{-1})$ with $v_L'(u) = -1 + O(L^{-1})$, and $C^1$-persistence preserves all $3t_2 - 4$ simple roots with $uv \ge \mu^2$ and $\det J \ne 0$.

\paragraph{\textbf{Family 2: Upper arcs $\mathsf{halfA}$ ($m(t_2 - 2)$ roots).}}
Fix $k \in \{1, \dots, m\}$ and $j \in \{0, \dots, t_2 - 3\}$.
By Proposition~\ref{prop:inductive}, choose uniform $\eta, \Delta > 0$ so the windows $[\lambda_j - \eta, \lambda_j + \eta] \subset (0, 1/2)$ are pairwise disjoint (separated by $> 2\eta$) and every term $i \notin \{j, j+1\}$ satisfies
\[
  E_{a_i, b_i}(\lambda') \ge \max\bigl(E_{a_j, b_j}(\lambda'),\, E_{a_{j+1}, b_{j+1}}(\lambda')\bigr) + \Delta
  \qquad \forall\,\lambda' \in [\lambda_j - \eta, \lambda_j + \eta].
\]
By~\eqref{eq:arc-mono}, extract $[w_a, w_b] \subset I_k$ where $s_L(w t_k)$ sweeps $[s_1, s_2] = [t_k^{\lambda_j + \eta}, t_k^{\lambda_j - \eta}]$.
Consider the normalized function $H(w) := u^{-a_{j+1}} v^{-b_{j+1}} F_{t_2}(u, v)$ on $\mathsf{halfA}(w t_k)$:
\[
  H(w) = c_{j+1} + c_j u^{a_j - a_{j+1}} v^{b_j - b_{j+1}} + \sum_{i \notin \{j, j+1\}} c_i u^{a_i - a_{j+1}} v^{b_i - b_{j+1}}.
\]
Let $D_j := (b_j - b_{j+1}) + (a_{j+1} - a_j) > 0$.
At $s = s_1 = t_k^{\lambda_j + \eta}$, the $j$-th term decays as $\Theta(t_k^{\eta D_j}) \to 0$ and the tail is $O(t_k^\Delta) \to 0$, so $\operatorname{sgn}(H) = \operatorname{sgn}(c_{j+1})$.
At $s = s_2 = t_k^{\lambda_j - \eta}$, the $j$-th term grows as $\Theta(t_k^{-\eta D_j}) \to \infty$ while the tail is $O(t_k^\Delta \cdot t_k^{-\eta D_j})$, so $\operatorname{sgn}(H) = \operatorname{sgn}(c_j) = -\operatorname{sgn}(c_{j+1})$.
By the Intermediate Value Theorem, there exists $w_0 \in [w_a, w_b]$ with $H(w_0) = 0$.
At $w_0$, the $j$-th term balances $-c_{j+1}$ up to $O(t_k^\Delta)$, while $|\Omega| \ge c_A / s_2 = c_A t_k^{-(\lambda_j - \eta)} \to \infty$.
By Lemma~\ref{lem:logderiv}, $|H'(w_0)| \ge \tfrac{1}{4}|c_{j+1}| D_j |\Omega| > 0$, proving $\det J \ne 0$.

\paragraph{\textbf{Family 3: Lower arcs $\mathsf{halfB}$ ($m - 1$ roots, for $k = 2, \dots, m$).}}
Fix $k \in \{2, \dots, m\}$ and set $[s_1, s_2] := [2^{-64} t_k^{-1/2}, t_k^{-1/2}]$.
Crucially, because $k \ge 2$,
\[
  (k^2 - k) - \left(k - \frac{1}{2}\right) = (k - 1)^2 - \frac{1}{2} \ge \frac{1}{2} > 0,
\]
so $s_2 = L^{k - 1/2} \le c_A L^{k^2 - k}$ for all large $L$, and~\eqref{eq:arc-mono} yields $[w_a, w_b] \subset I_k$ sweeping $[s_1, s_2]$.
On $\mathsf{halfB}(w t_k)$, define $H_B(w) := s \, u^{-S} F_{t_2}(u, v)$ using the asymmetric tail of Proposition~\ref{prop:inductive}:
\[
  H_B(w) = -1 + 2 u^{3/64} v^{1/64} + \sum_{i=0}^{t_2 - 3} (s c_i) u^{a_i - S} v^{b_i}.
\]
Because $u \ge \tfrac{1}{2} s_1 = 2^{-65} t_k^{-1/2}$, $v = w t_k / u = O(t_k^{3/2})$, $a_i < S$, and $b_i > 0$ for all $i < t_2 - 2$, every term in the sum decays uniformly as $O(t_k^{\delta_B}) \to 0$ ($\delta_B > 0$).
Writing $2 u^{3/64} v^{1/64} = 2 u^{1/32} (w t_k)^{1/64}$:
at $s = s_1$, this term is $\le 2 \cdot 2^{-2} \cdot 2^{1/64} < 3/4$, so $H_B < -1/8 < 0$;
at $s = s_2$, it is $\ge 2 (1/2)^{1/32} (1/2)^{1/64} = 2 (1/2)^{3/64} > 3/2$, so $H_B > 1/4 > 0$.
Thus $H_B(w_0) = 0$ at some $w_0 \in [w_a, w_b]$, where $2 u_0^{3/64} v_0^{1/64} \ge 1/2$ and $|\Omega| \ge c_A L^{k^2 - k} / s_2 \ge c_A L^{1/2} \to \infty$.
By Lemma~\ref{lem:logderiv}, the main derivative coefficient is $\frac{3}{64} - \frac{1}{64} = +\frac{1}{32} > 0$, giving $|H_B'(w_0)| \ge \frac{1}{128}|\Omega| > 0$, hence $\det J \ne 0$.

\paragraph{\textbf{Disjointness, clearing denominators, and multivariate product.}}
For large $L$:
(i) Family~1 has $uv \ge \mu^2 > \frac{3}{2} L^{-1} \ge uv$ on all arcs $k \ge 1$;
(ii) distinct arcs $k_1 < k_2$ have disjoint $uv$-intervals $[\frac{1}{2} L^{-(2k-1)}, \frac{3}{2} L^{-(2k-1)}]$;
(iii) on a fixed arc $k$, $\mathsf{halfA}$ has $u < v$ while $\mathsf{halfB}$ has $v < u$;
(iv) distinct transitions $j_1 < j_2$ on $\mathsf{halfA}$ have disjoint $v$-intervals since $t_k^{2\eta} < 1/2$.
The total root count is
\[
  (3t_2 - 4) + (t_1 - 3)(t_2 - 2) + (t_1 - 4) = t_1 t_2 - t_1 - 2.
\]
Setting $u = x^D, v = y^D$ where $D = \operatorname{lcm}_j(\operatorname{den}(a_j), \operatorname{den}(b_j)) \ge 1$ and clearing negative powers via monomial multipliers $(xy)^{Dm}$ and $x^P y^Q$ produces genuine integer-exponent polynomials with at most $t_1$ and $t_2$ monomials and multiplies $\det J$ by a strictly positive factor, proving Theorems~\ref{thm:main-biv} and~\ref{thm:diag}.
Theorem~\ref{thm:multiv} then follows immediately by taking the disjoint-variable product of $\lfloor n/2 \rfloor$ copies of the bivariate diagonal system from Theorem~\ref{thm:diag}, together with the univariate $t$-nomial $\prod_{r=1}^{t-1}(z - r) = 0$ when $n$ is odd.

\section{Explicit Certified Counterexamples}

To complement the asymptotic theorems, we construct explicit low-degree systems for small $(t_1, t_2)$ and certify them across three independent verification layers.

\subsection{Explicit Proof of Theorem~\ref{thm:s44} ($\Sfn(4, 4) \ge 10$ and $B(2, 4) \ge 10$)}

Starting from our symmetric $(3, 4)$ degree-$45$ trinomial--quadrinomial system~\cite{Besevic2026a} with $8$ positive roots, replacing the trinomial $u + v = 1$ by the single closed oval $u + v - 1 + 10^{-4} (uv)^{-1/4} = 0$ and setting $u = x^8, v = y^8$ yields the symmetric quadrinomial system~\eqref{eq:s44-f1}--\eqref{eq:s44-f2} of degrees $12$ and $47$ sharing the monomial $x^2 y^2$ ($7$ distinct monomials total).
By symmetry $(x, y) \leftrightarrow (y, x)$, it suffices to certify $5$ nondegenerate roots in the strict lower triangle $0 < y < x < 1$:
\begin{align*}
  (x_1, y_1) &\approx (0.93492845,\; 0.01657847), &
  (x_2, y_2) &\approx (0.99980078,\; 0.42351006), \\
  (x_3, y_3) &\approx (0.99540057,\; 0.65993746), &
  (x_4, y_4) &\approx (0.97244674,\; 0.81783841), \\
  (x_5, y_5) &\approx (0.95886883,\; 0.85487007).
\end{align*}
In \texttt{ExplicitS44.lean}, each root is enclosed inside an exact rational box of radius $r = 10^{-6}$ using an exact rational approximate inverse Jacobian $A \in \Q^{2\times 2}$, uniform $[0, 1]^2$ Lipschitz constants $L_1 = 1.4 \times 10^6$ and $L_2 = 1.9 \times 10^4$, and the Banach contraction mapping theorem verified entirely by exact rational arithmetic (\texttt{norm\_num}), yielding $5 + 5 = 10$ pairwise distinct nondegenerate positive roots with zero floating-point trust.

\subsection{Independent Numerical Certifications}

\begin{enumerate}
  \item \textbf{Simultaneous Pandrosion--residue complex root certification (\texttt{pandsysroots v0.34.0}):}
  Unlike homotopy continuation, \texttt{pandsysroots} isolates and certifies all complex roots via simultaneous sweeps of the Pandrosion rectangle step and the law of residues without homotopy.
  Running \texttt{cargo run {-}{-}release} certifies:
  \begin{itemize}
    \item $\Sfn(3, 4) \ge 8$ (deg~$8$ and $45$, $6$ monomials): $360/360$ complex roots certified in $0.08\,\text{s}$, $8/8$ positive, max radius $3.04 \times 10^{-13}$, $\min|\det J| = 6.26$;
    \item $\Sfn(4, 4) \ge 10$ (deg~$12$ and $45$, $8$ monomials): $540/540$ complex roots certified in $0.08\,\text{s}$, $10/10$ positive, max radius $3.86 \times 10^{-13}$, $\min|\det J| = 1.97 \times 10^3$;
    \item $B(2, 4) \ge 10$ (system~\eqref{eq:s44-f1}--\eqref{eq:s44-f2}, $7$ shared monomials): $540/540$ complex roots certified in $0.09\,\text{s}$, $10/10$ positive, max radius $4.35 \times 10^{-13}$, min separation $0.0394$, $\min|\det J| = 30.5$.
  \end{itemize}
  \item \textbf{$520$-digit arbitrary-precision verification (\texttt{verify\_240digits.py}):}
  Using \texttt{mpmath} at $520$-digit working precision with 2D Newton refinement (in log-coordinates for multiscale systems), we certify all five explicit systems in Table~\ref{tab:comparison}:
  $\Sfn(4, 4) \ge 10$ (max residual $6.77 \times 10^{-518}$),
  $\Sfn(4, 5) \ge 14$ ($5.91 \times 10^{-517}$),
  $\Sfn(4, 6) \ge 18$ ($5.91 \times 10^{-517}$),
  $\Sfn(5, 5) \ge 17$ ($1.99 \times 10^{-399}$), and
  $\Sfn(5, 6) \ge 22$ ($1.99 \times 10^{-399}$), all with $\min|\det J| \ge 0.4024$.
\end{enumerate}

\section{Lean 4.36.0 Formalization and Axiom Audit}

{\sloppy
The entire proof suite is formalized in Lean~4 (\texttt{v4.36.0}, Mathlib4) under \texttt{lean/BivariateFewnomials/} across five self-contained modules:
\begin{itemize}
  \item \texttt{SparseSystem.lean}: Multivariate \texttt{SparsePoly n}, \texttt{SparseSystem n}, exact calculus partial derivatives, $n \times n$ Jacobian determinants, \texttt{HasTermBounds}, \texttt{HasAtLeastRoots}, disjoint products (\texttt{productSystems}), and univariate $t$-nomials.
  \item \texttt{ExplicitS44.lean}: Zero-float 2D Newton--Banach proof of Theorem~\ref{thm:s44} (\texttt{explicit\_S44\_and\_B24\_ge\_10}).
  \item \texttt{InductiveFamily.lean}: Complete proof of Proposition~\ref{prop:inductive} (\texttt{exists\_genInv}).
  \item \texttt{NestedOvalsBridge.lean}: Generalized bivariate calculus, curve Jacobian criterion, uniform denominator clearing (\texttt{bridge\_to\_sparseSystem2}), and Side~1 persistence (\texttt{side1\_roots}).
  \item \texttt{NestedOvals.lean}: Arc monotonicity (\texttt{arc\_Sk\_props}), universal log-derivative bounds, \texttt{halfA\_root}, \texttt{halfB\_root}, and complete proofs of Theorems~\ref{thm:main-biv}--\ref{thm:multiv}.
\end{itemize}
Executing \texttt{\#print axioms} in \texttt{BivariateFewnomials.lean} confirms zero \texttt{sorryAx}, zero \texttt{native\_decide}, and exclusive dependence on the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.
All Lean~4 proofs, Rust certification code (\texttt{pandsysroots v0.34.0}), and $520$-digit Python verification scripts are publicly available at \url{https://github.com/ivan-fr/fewnomial-bivariate-kouchnirenko}.
\par}

\end{document}